\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,mathrsfs,amsmath,amssymb,amsthm,mathtools,esint}
\usepackage[letterpaper,textwidth=16.3cm,textheight=25.2cm,
            centering,headsep=17pt]{geometry}
\usepackage{microtype,xcolor,array,booktabs,xurl}
\definecolor{ink}{HTML}{194B65}
\usepackage[unicode,colorlinks=true,allcolors=ink,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={A Banach--Lie criterion for infinite-dimensional Carnot groups},pdfauthor={Yibo Peng, Haotian Tang, Zhihao Zheng},pdfsubject={Mathematics},pdfkeywords={Infinite-dimensional Carnot groups, Banach--Lie groups, homogeneous distances, local convexity}}
\ifdefined\pdfgentounicode\pdfgentounicode=1\fi
\ifdefined\pdfinterwordspaceon\pdfinterwordspaceon\fi

\allowdisplaybreaks[1]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{remark}

\numberwithin{equation}{section}

\title[A Banach--Lie criterion for Carnot groups]{A Banach--Lie criterion for infinite-dimensional Carnot groups}
\author[Y. Peng]{Yibo Peng\textsuperscript{1}}
\author[H. Tang]{Haotian Tang\textsuperscript{1}}
\author[Z. Zheng]{Zhihao Zheng\textsuperscript{2}}
\makeatletter
\renewcommand{\@setauthors}{%
  \begingroup
    \centering\author@andify\authors
    \vskip 12pt
    {\normalsize\scshape\authors\par}
    \vskip 5pt
    {\footnotesize
      \textsuperscript{1}\,School of Mathematical Sciences, Beijing Normal University, Beijing, China\par
      \textsuperscript{2}\,School of Physics and Astronomy, Beijing Normal University, Beijing, China\par}
    \vskip 6pt
  \endgroup}
\renewcommand{\subsection}{\@startsection{subsection}{2}%
  \z@{.78\linespacing\@plus.25\linespacing\@minus.12\linespacing}%
  {.28\linespacing}{\normalfont\normalsize\bfseries\raggedright}}
\makeatother

\date{}
\subjclass[2020]{Primary 22E66; Secondary 22E25, 46A16, 53C17}
\keywords{Infinite-dimensional Carnot groups, Banach--Lie groups, homogeneous distances, local convexity}
\newcommand{\Z}{\mathbb Z}
\begin{document}
\begin{abstract}
We characterize nilpotent infinite-dimensional Carnot groups that are topologically isomorphic to stratified Banach--Lie groups by a uniform convex-hull bound for the homogeneous coordinate unit balls on their finite-dimensional filtrations. The criterion is independent of the choice of filtration and admits a test at one finite averaging length for each layer. For every fixed nonabelian $s$-step Carnot group, its countable $\ell^p$ product has this Banach--Lie structure exactly when $p\ge s$, although its algebraic commutator subgroup is closed and homeomorphic to a Banach space for every $1\le p<\infty$.
\end{abstract}
\maketitle

\section{Introduction}\label{sec:intro}
Le Donne, Li and Moisala \cite{LLM} introduced metric scalable groups to generalize differentiability theory to infinite-dimensional nonabelian groups; their filtration by finite-dimensional Carnot subgroups yields G\^ateaux differentiability points for real-valued Lipschitz functions. They construct countable $\ell^p$ products (Proposition 5.8) and exclude a Banach--Lie structure for the $\ell^1$ product of the first Heisenberg group by its additive central $\ell^{1/2}$ topology (Proposition 5.10). Eldredge, Gordina, Le Donne and Li \cite{EGLL}, motivated by null sets in these groups, give a stratified Banach--Lie structure when the commutator subgroup is locally compact (Theorem 4.1). Their Question 8.2 seeks a general nilpotent criterion and asks whether the commutator's homeomorphism to a Banach space suffices. We distinguish that topological condition from normability: uniform convex-hull bounds on layer gauges give the general criterion, and countable $\ell^p$ products have sharp Banach--Lie threshold $p=s$ while their algebraic commutators remain closed and homeomorphic to Banach spaces.

Let $G$ be a metric scalable group admitting an increasing sequence $(N_m)$ of finite-dimensional Carnot subgroups with dense union, a compatible left-invariant complete distance $d$, and dilations $\delta_t$, in the sense of \cite[Definitions 1.1--1.4]{EGLL}. Assume that $G$ is nilpotent of finite step $s$. Each $N_m$ is thereby of step at most $s$. Let $E_{m,i}$ denote its degree-$i$ Lie algebra layer (possibly zero), and write
\[
 q_i(X)=d(e,\exp X)^i,\qquad B_{m,i}=\{X\in E_{m,i}:q_i(X)\le1\}.
\]
Finite-dimensional inclusions are smooth Lie group homomorphisms, since they are continuous homomorphisms of finite-dimensional Lie groups; the fact that inclusions commute with the dilations makes the induced linear maps preserve each weight. Thus we use compatible exponential coordinates on the algebraic union. Each $q_i$ is absolutely homogeneous of degree one for the ordinary real scalar multiplication in its layer.

\begin{theorem}\label{criterion}
For a nilpotent $G$ as above, the following are equivalent:
\begin{enumerate}
 \item $G$ is isomorphic to a stratified Banach--Lie group by a dilation-preserving topological group isomorphism.
 \item $G$ is isomorphic to a stratified Banach--Lie group by a topological group isomorphism, without any requirement concerning the dilations.
 \item For one filtration by finite-dimensional Carnot subgroups, the convex-hull bounds are uniform:
 \begin{equation}\label{conv}
 \sup_{m,\,2\le i\le s}\ \sup_{X\in\operatorname{conv}B_{m,i}}q_i(X)<\infty.
 \end{equation}
\end{enumerate}
If these conditions hold, \eqref{conv} holds for every such filtration. An empty family of higher layers imposes no condition.
\end{theorem}

For the second result let $H$ be a fixed nonabelian finite-dimensional Carnot group of step $s$, with a homogeneous left-invariant distance $d_H$, and let $G_p=\ell^p(H)$ for $1\le p<\infty$, with coordinatewise group operations and dilations.

\begin{theorem}\label{product}
The group $G_p$ is topologically isomorphic to a stratified Banach--Lie group if and only if $p\ge s$. For all these exponents $p$ (including those below $s$), the algebraic subgroup $[G_p,G_p]$ is closed in $G_p$ and homeomorphic as a topological space to a separable Banach space. Thus homeomorphism of the algebraic commutator subgroup to a Banach space is not sufficient in Question 8.2 of \cite{EGLL}.
\end{theorem}

Section~\ref{sec:layers} constructs the graded completion and proves the uniform estimates. Section~\ref{sec:criterion} establishes the convexity criterion, Section~\ref{sec:averages} reduces its finite-dimensional tests to one averaging length per layer, and Section~\ref{sec:products} analyzes the countable products and their commutator subgroups.

\section{Extracting the layers before assuming a Banach structure}\label{sec:layers}
We first establish uniform algebraic estimates on the union of the filtration. They apply more generally to a nested union of positively graded simply connected nilpotent Lie groups of uniformly bounded top weight $s$, not necessarily generated by their first layers, equipped with a consistent homogeneous distance. Write $|g|=d(e,g)$, $E_i=\bigcup_m E_{m,i}$ for the algebraic layer, and $D=\bigcup_m N_m$. All calculations involving finitely many inputs are performed in a common finite-dimensional group. The Baker--Campbell--Hausdorff (BCH) series is a finite polynomial of total weighted degree bounded by $s$, with universal coefficients.

\subsection{Algebraic extraction of the first nonzero layer}
\begin{lemma}\label{lem:extraction}
On the algebraic union $D$, whenever $\log g$ has no components below weight $i$, its degree-$i$ exponential is obtained by a group expression and satisfies $|\exp((\log g)_i)|\le C_i|g|$ for a constant depending only on $i$ and $s$. The layer quasi-norms satisfy the uniform sum and bracket estimates \eqref{sum}--\eqref{bracket}. The first layer $q_1$ is a norm.
\end{lemma}
\begin{proof}
Suppose $\log g$ has no components of weights below $i$. Initialize $v=g$ and successively for $k=i+1,\ldots,s$ replace
\[
 v\longleftarrow v^{2^k}(\delta_2 v)^{-1}.
\]
Before the $k$-th step only weights $i$ and weights at least $k$ may occur. Write these lower components of $\log v$ as $X_i+X_k$. The BCH formula for the displayed product, through weight $k$, contains no bracket terms: the only potentially low two inputs are proportional copies of $X_i$, hence commute, and brackets involving a weight-$k$ input have weight greater than $k$. The new weight-$i$ coefficient is $(2^k-2^i)X_i$ and the weight-$k$ coefficient is zero. Induction leaves the pure weight-$i$ exponential, with its coefficient multiplied by
$\kappa_i=\prod_{k=i+1}^s(2^k-2^i)>0$.
Apply the final dilation $\delta_{\kappa_i^{-1/i}}$. Denoting the result by $P_i(g)$, we have
\begin{equation}\label{extract}
 P_i(g)=\exp((\log g)_i),\qquad
 |P_i(g)|\le C_i|g|,\qquad
 C_i=\kappa_i^{-1/i}\prod_{k=i+1}^s(2^k+2).
\end{equation}
The bound follows from $|v^n|\le n|v|$, $|v^{-1}|=|v|$, $|\delta_2v|=2|v|$, and iterated triangle inequalities, with the final dilation factor. For $i=s$ the empty products are one and there is nothing to eliminate. In particular, $C_i$ depends only on $i$ and $s$.

For any finite family $X_l\in E_i$, the layer-$i$ coefficient of $\log(\prod_l\exp X_l)$ is $\sum_l X_l$. Applying \eqref{extract} and the triangle inequality gives
\begin{equation}\label{sum}
 q_i\left(\sum_l X_l\right)^{1/i}
 \le C_i\sum_l q_i(X_l)^{1/i}.
\end{equation}
For the first layer a stronger triangle inequality holds without $C_i$: for $X,Y\in E_1$, the finite-dimensional Trotter formula
$\exp(X+Y)=\lim_{n\to\infty}(\exp(X/n)\exp(Y/n))^n$
follows from the BCH expansion, since multiplying the logarithm of the inner product by $n$ leaves $X+Y+O(1/n)$. Applying the homogeneous distance and its triangle inequality yields $q_1(X+Y)\le q_1(X)+q_1(Y)$. Thus $q_1$ is itself a norm.

For $i+j\le s$, the group commutator of $\exp X$ and $\exp Y$, with $X\in E_i$, $Y\in E_j$, has first possible logarithmic weight $i+j$ equal to $[X,Y]$: expand conjugation as $\exp(\exp(\operatorname{ad}X)Y)$ and then multiply by $\exp(-Y)$, retaining the first noncancelling weight. Normalize $X$ and $Y$ individually to have $q_i(X)=q_j(Y)=1$ when nonzero; the associated commutator has radius at most four. Extracting its layer of weight $i+j$ via \eqref{extract} and scaling back by ordinary bilinearity proves
\begin{equation}\label{bracket}
 q_{i+j}([X,Y])\le (4C_{i+j})^{i+j}q_i(X)q_j(Y).
\end{equation}
Zero inputs and weights above $s$ are automatic. Iterated brackets and finite sums of such brackets are therefore bounded by the corresponding scalar products and sums, using \eqref{sum} with a fixed number of summands.
\end{proof}

\subsection{The algebraic union and its completion}
\begin{proposition}\label{prop:completion}
The metric completion of each layer $E_i$ for the translation-invariant metric constructed in the proof has a complete topological vector space structure. The brackets extend continuously, and the original group is isomorphic as a topological scalable group to their finite direct sum with the BCH law.
\end{proposition}
\begin{proof}
Set
\[
 a_i(X)=\inf\left\{\sum_l q_i(X_l)^{1/i}\colon 
 X_l\in E_i,\ \sum_l X_l=X,\ \text{a finite sum}\right\}.
\]
Equation \eqref{sum} gives $C_i^{-1}q_i(X)^{1/i}\le a_i(X)\le q_i(X)^{1/i}$. The one-term decomposition gives the upper bound, and the lower holds for every admissible decomposition. Concatenating decompositions shows that $a_i$ is subadditive; it is symmetric and scalar-homogeneous with exponent $1/i$. Hence $a_i(X-Y)$ is a translation-invariant metric; its $i$-th power is a quasi-norm with triangle inequality after taking the $i$-th root. Take the metric completion $\widehat E_i$. Linear addition, inverse and scalar multiplication extend to this completion: addition and inverse are isometrically controlled by the triangle inequality, and scalar multiplication obeys $a_i(tX)=|t|^{1/i}a_i(X)$, which also gives joint continuity for varying scalars by bounding the contribution from their difference on bounded sets. In particular this gives a complete topological vector space, not necessarily locally convex. The norm property for $i=1$ means $\widehat E_1$ is Banach. Equation \eqref{bracket}, together with the comparisons of $a_i$ and $q_i$, extends each bracket continuously to the respective completed layers: a difference of bracket values splits into a sum of two brackets with one difference input and bounded other inputs. The original bilinearity, antisymmetry and Jacobi identity hold on the completions by continuity.

We show that the actual group completion is exactly this finite direct sum with BCH multiplication. Starting with $g$, extract its first layer $U_1=(\log g)_1$ via \eqref{extract}, multiply by $\exp(-U_1)$ on the left and extract its second layer, continuing in ascending order. At step $i$ the remainder has no lower weight and \eqref{extract} bounds its extracted component by a constant times the radius of the remainder. Triangle inequalities show the next remainder's radius bounded by a fixed multiple of the previous one. Since there are at most $s$ steps this gives
\[
 g=\prod_{i=1}^s \exp U_i,\qquad
 q_i(U_i)^{1/i}\le C_s|g|.
\]
Conversely any such product has radius at most the sum of its constituent radii. The change from these ordered-product coordinates to first-kind coordinates $X_i=(\log g)_i$ is triangular: the weight-$i$ part is $U_i$ plus a finite Lie polynomial in lower weights. Its inverse is obtained successively by subtracting those polynomials, so both changes of coordinates involve only finitely many universal weighted Lie polynomials. Equations \eqref{sum} and \eqref{bracket} give boundedness of both transformations on their respective coordinate unit sets; rescale by the common graded dilation to get
\begin{equation}\label{radiuscomp}
 |g|\asymp_s \max_i q_i(X_i)^{1/i}.
\end{equation}
In detail, when the maximum ordered-product radius is one, each bracket monomial for $X_i$ is bounded in $q_i$ by repeated \eqref{bracket}, and their sum is bounded by \eqref{sum}; the same argument for the triangular inverse gives control of the $U_i$ by the $X_i$. All monomials scale with their layer weight, so the general comparison follows.

For two elements $g=\exp X$ and $h=\exp Y$ with radii at most $R$, let $Z=\log(g^{-1}h)$, $D_0=\max_i q_i(Y_i-X_i)$. Then
\begin{equation}\label{bounded}
 D_0\le C_{R,s}d(g,h),\qquad
 d(g,h)\le C_{R,s}D_0^{1/s}.
\end{equation}
For the first inequality, $Y=\operatorname{BCH}(X,Z)$ and all terms of $Y-X$ contain at least one $Z$ component. Equation \eqref{radiuscomp} bounds $q_i(Z_i)$ by $C_sd(g,h)^i$. Since $d(g,h)\le2R$, each term containing at least one such component is bounded by a constant times $d(g,h)$ using \eqref{bracket} and the bounds on $X$. Finite sums are controlled by \eqref{sum} after raising it to the layer power. For the second inequality write $Z=\operatorname{BCH}(-X,X+(Y-X))$. All pure $X$ terms cancel, so again each term contains at least one component of $Y-X$, and boundedness of $X,Y$ and \eqref{sum}--\eqref{bracket} give $q_i(Z_i)\le C_{R,s}D_0$. For $D_0\le1$ the maximum of $D_0^{1/i}$ over the weights is $D_0^{1/s}$; for larger $D_0$ use $d(g,h)\le2R$. Equation \eqref{radiuscomp} now implies the second bound.

It follows from \eqref{radiuscomp}--\eqref{bounded} that a Cauchy sequence in $D$ in the group metric has Cauchy coordinates in each completed layer; conversely coordinatewise Cauchy sequences have bounded coordinates and thus bounded group radii, and are group Cauchy. Every tuple of completed coordinates can be approximated by tuples in the algebraic layers, each finite tuple belonging to some common filtration subgroup. The estimates also identify two sequences precisely when they represent the same completed tuple, and give continuous inverse correspondences on bounded neighborhoods. The BCH product and the coordinate dilations extend by continuity (the bracket and all finite polynomial operations have already been extended). Since $G$ itself is complete, $D$ is dense, and its given group operations and dilations are continuous, the correspondence gives a dilation-preserving topological group isomorphism
\begin{equation}\label{completion}
 G\cong \bigoplus_{i=1}^s\widehat E_i
\end{equation}
with the extended BCH group law.
\end{proof}

\section{The convexity criterion}\label{sec:criterion}
Assume \eqref{conv} for some filtration, with bound $C\ge1$. On each nonzero algebraic layer $E_i$, $i\ge2$, put
\[
 b_i(X)=\inf\left\{\sum_l q_i(X_l)\colon X_l\in E_i,
                          \sum_l X_l=X,\ \text{a finite sum}\right\}.
\]
Then $b_i(X)\le q_i(X)$ by the one-term decomposition. For any nontrivial decomposition with total cost $T>0$, all the vectors occur in some single $E_{m,i}$. Discard zero terms and write
\[
 \frac{X}{T}=\sum_l\frac{q_i(X_l)}{T}\frac{X_l}{q_i(X_l)}
             \in \operatorname{conv}B_{m,i}.
\]
It follows from \eqref{conv} and ordinary absolute homogeneity that $q_i(X)\le CT$, and taking the infimum gives $q_i(X)\le Cb_i(X)$. The zero-cost decompositions yield only $X=0$. Concatenation of decompositions gives the triangle inequality for $b_i$, scaling gives absolute homogeneity, and the lower bound by $q_i/C$ gives positive definiteness. Thus $b_i$ is a norm, uniformly equivalent to $q_i$ on the algebraic layer. Set $b_1=q_1$.

These norms induce the same layer completions as the metrics $a_i$, since $a_i\asymp q_i^{1/i}\asymp b_i^{1/i}$; their Cauchy sequences and convergence are identical. The completions $\widehat E_i$ are therefore separable Banach spaces (each algebraic layer is a countable ascending union of finite-dimensional spaces). Equation \eqref{bracket} becomes a bounded bilinear bracket estimate in the $b_i$ norms. On their finite Banach direct sum the extended Lie algebra is positively graded, with step at most $s$, and the closure of the Lie algebra generated by its first layer is the whole algebra: every finite-dimensional filtration Lie algebra is generated by its own first layer, and their algebraic union is dense by construction. Its BCH group is thus a stratified Banach--Lie group in the sense of \cite[Section 2.2]{EGLL}. Its topology and dilation under \eqref{completion} are exactly the original ones. This proves (3)$\Rightarrow$(1), while (1)$\Rightarrow$(2) is immediate from forgetting dilation compatibility.

For the converse let $J:G\to G'$ be any topological group isomorphism onto a stratified Banach--Lie group $G'$, in its BCH coordinates as in \cite{EGLL}. We use the underlying Banach norm of $G'$ and its logarithm, and define on the algebraic direct sum of layers of $D$ the map
\[
 T(X)=\log(J(\exp X)).
\]
We show that $T$ is $\mathbb{R}$-linear. Indeed, the exponential and logarithm on the target are global inverse coordinate maps, and the $n$-th power has logarithm multiplied by the integer $n$ in a nilpotent BCH group, so every nonzero integer root is unique. The isomorphism carries powers and roots to powers and roots; therefore $T(tX)=tT(X)$ for rational $t$. Continuity of the exponential line in the source, the isomorphism, and the target logarithm extends this to real $t$. For additivity take $X,Y$ in a common finite-dimensional filtration algebra. Its Trotter identity gives
\[
 J(\exp(X+Y))=\lim_{n\to\infty}
  \big(J(\exp(X/n))J(\exp(Y/n))\big)^n.
\]
The finite BCH polynomial in the target, evaluated at $T(X)/n,T(Y)/n$ and then multiplied by $n$, converges in its Banach norm to $T(X)+T(Y)$ since each remaining term has ordinary degree at least two and bounded bracket norm. Taking global target logarithms yields additivity.

The maps $J,J^{-1}$ and both coordinate maps are continuous at the identity, so for each layer $i$ the two absolutely homogeneous functions $q_i(X)$ and $\|T(X)\|$ control each other's small neighborhoods, with bounds independent of the location in the filtration. More explicitly, continuity of $J$ gives a number $r_i>0$ such that $q_i(X)<r_i$ implies $\|T(X)\|\le1$; here $d(e,\exp X)=q_i(X)^{1/i}$. Homogeneity at $t=r_i/(2q_i(X))$ then gives $\|T(X)\|\le 2q_i(X)/r_i$ for all nonzero $X$. Continuity of $J^{-1}$ gives $r'_i>0$ such that $\|T(X)\|<r'_i$ implies $q_i(X)\le1$, and the analogous scaling argument gives $q_i(X)\le 2\|T(X)\|/r'_i$. The zero vector is automatic, and injectivity of $T$ handles the nonzero cases. Thus
\[
 c_iq_i(X)\le\|T(X)\|\le C_i' q_i(X)\qquad(X\in E_i).
\]
For a convex combination of unit-ball vectors, linearity and the triangle inequality in the target imply $\|T(X)\|\le C_i'$, hence $q_i(X)\le C_i'/c_i$. There are only finitely many weights, so this is the uniform estimate \eqref{conv}. The argument applies to whichever filtration is supplied, proving its independence and (2)$\Rightarrow$(3). This completes Theorem~\ref{criterion}.

The same necessity argument has a useful refinement: if the algebraic commutator subgroup with its subspace topology is topologically isomorphic as a group to the BCH group of a nilpotent Banach Lie algebra, then $G$ is a stratified Banach--Lie group. Indeed for every $i\ge2$, the exponentials of $E_{m,i}$ lie in the commutator subgroup of $N_m$ (as follows, for example, by the finite-dimensional bracket generation and successive correction described in Section~\ref{sec:products}). The logarithm of that isomorphism is additive and real-homogeneous on the union of all these higher-layer algebras by the same power, root and Trotter arguments, with convergence in the subspace topology. This gives the same norm comparisons there. The first layer is already normable and \eqref{conv} follows. Mere homeomorphism of the commutator subgroup as a space does not give additivity of this map and is a strictly weaker hypothesis.

\section{One averaging length in each finite-dimensional layer}\label{sec:averages}
For a fixed nonzero finite-dimensional layer write $B=B_{m,i}$ and $d_0=\dim E_{m,i}\ge1$. A zero-dimensional layer consists of zero alone, and automatically satisfies the convex-hull condition. Its unit ball is compact, contains a neighborhood of zero, and is star-shaped about zero: $q_i$ is continuous and positive on the finite-dimensional ordinary unit sphere, and absolutely one-homogeneous. Define
\[
 M=\max_{\operatorname{conv}B}q_i,\qquad
 M_n=\max_{X_l\in B,\,1\le l\le n}q_i\!\Bigl(\frac1n\sum_{l=1}^n X_l\Bigr).
\]
Both maxima exist since the convex hull of a compact subset of a finite-dimensional space is compact, and finite products of compact sets are compact. \begin{proposition}\label{prop:averages}
For every integer $n\ge d_0$,
\begin{equation}\label{averages}
 M_n\le M\le\frac{n}{n-d_0+1}M_n.
\end{equation}
\end{proposition}
\begin{proof}
The first inequality follows directly because every equal-weight average lies in the convex hull. For the second take a point $X$ where $q_i$ attains $M$. It is nonzero, since the ball contains nonzero vectors; and it lies on the boundary of the convex hull, since otherwise scaling it slightly away from zero stays in the hull and strictly increases $q_i$. Choose a supporting hyperplane at $X$. In any expression for $X$ as a convex combination of points of $B$, all points with positive weights lie in that hyperplane: a supporting functional has its maximum there, so the average can attain that same maximum only when all positive-weight points attain it. The affine dimension is at most $d_0-1$. If a representation has more than $d_0$ points with positive coefficients $\alpha_j$, they admit a nontrivial affine dependence $\sum_j c_jX_j=0$ and $\sum_j c_j=0$. Some $c_j>0$ because the coefficients sum to zero and are not all zero. Set $t=\min_{c_j>0}\alpha_j/c_j>0$ and replace each weight by $\alpha_j-tc_j$. The weights remain nonnegative, sum to one, give the same $X$, and at least one becomes zero. Iteration gives $X=\sum_{r=1}^k\alpha_r X_r$ with $k\le d_0$.

Multiply the weights by the positive integer $N=n-d_0+1$. Each number $N\alpha_r$ can be split into $\lceil N\alpha_r\rceil$ parts in $(0,1]$ (omit zero weights). The sum of the ceiling increments is strictly less than $k\le d_0$, and the total ceiling sum is an integer, so the number of parts is at most $N+d_0-1=n$. Multiplying the corresponding $X_r$ by each part gives vectors of $B$ by its star-shaped property. Pad by zeros to get exactly $n$ vectors of $B$, whose sum is $NX$. Therefore $M_n\ge q_i(NX/n)=(N/n)M$, proving \eqref{averages}.
\end{proof}

Taking $n=2d_0-1$ makes the right comparison factor at most two, including the case $d_0=1$. Hence \eqref{conv} is equivalent to the uniform boundedness of $M_{2\dim E_{m,i}-1}$ over the nonzero higher layers.

There is also a fixed-length combinatorial characterization.
\begin{proposition}\label{prop:return}
Fix an integer $n\ge1$. For $x\in E_{m,i}$ let $A=E_{m,i}\times\Z$ and define
\[
 S=(B\times\{1\})\cup\{(-nx,-n)\}.
\]
The point $x$ fails to be an $n$-term average of points of $B$ if and only if there is a function
\begin{equation}\label{return}
 \begin{gathered}
 h\colon A\longrightarrow\{1,\ldots,n+2\},\\
 h(0)=n+2,\qquad h(s)=1\quad(s\in S),\\
 h(u+s)\le h(u)+1\qquad(u\in A,\ s\in S).
 \end{gathered}
\end{equation}
\end{proposition}
\begin{proof}
By the integer coordinate, a positive return to zero must use $n$ elements of $B\times\{1\}$ per copy of $(-nx,-n)$. Thus the return length is a positive multiple of $n+1$, and a return of length $n+1$ is equivalent to $x$ being an $n$-term average of points of $B$. For necessity, define $h(u)$ as the minimum positive length of a sum of elements of $S$ equal to $u$, truncated at $n+2$; set it to $n+2$ when no such finite sum exists. The excluded return, together with the multiples-of-$n+1$ condition, gives $h(0)=n+2$. On $S$ there are length-one representations and the points are nonzero in their integer coordinate, hence $h(s)=1$. Appending one element to an untruncated shortest representation proves the last inequality; for a saturated value the inequality is automatic. Conversely if a representation of zero had length $n+1$, applying the last inequality successively from its first term and using $h(s)=1$ would give $h(0)\le n+1$, a contradiction. Consequently $M_n\le C$ if and only if \eqref{return} holds for every $x$ with $q_i(x)>C$. The averaging-length criterion thus has an exact discrete return formulation.
\end{proof}

\section{Products and the topological commutator obstruction}\label{sec:products}
Let $H$ be as in Theorem~\ref{product}, write $|h|_H=d_H(e,h)$, and set
\[
 G_p=\left\{(h_n):\sum_{n\ge1}|h_n|_H^p<\infty\right\},\qquad
 d_p(h,k)=\left(\sum_{n\ge1}d_H(h_n,k_n)^p\right)^{1/p}.
\]
This is the product construction of \cite[Proposition 5.8]{LLM}. Coordinatewise multiplication and inversion preserve $G_p$ by $|uv|_H\le|u|_H+|v|_H$ and $|u^{-1}|_H=|u|_H$. The $\ell^p$ metric is left invariant by the left invariance in each factor, and dilation scales it by the absolute value of its parameter. Convergence in $d_p$ is equivalent to convergence in all fixed coordinates together with uniform smallness of the tails of the radii of the convergent sequence and its limit. In one direction use $|h_n|_H\le d_H(h_n,k_n)+|k_n|_H$ and Minkowski; in the other, split into finitely many coordinates and the tails, using $d_H(h_n,k_n)\le |h_n|_H+|k_n|_H$ on the tails. The finite-coordinate criterion and the same radius bound for products prove continuity of multiplication, inversion and joint dilation. Completeness follows from the completeness of each factor: a $d_p$-Cauchy sequence converges coordinatewise, and Fatou's lemma applied to its distances to any fixed member shows that the limiting sequence lies in $G_p$ and that convergence is in $d_p$. Finite-support sequences are dense because the defining series converges. The first $m$ factors form a Carnot filtration, and the step of the product is exactly $s$: all commutators of length greater than $s$ vanish coordinatewise, and the inclusion of one factor realizes the step-$s$ lower bound.

Let $W_i$ be the weight-$i$ layer of $H$. In each finite-support product layer,
\[
 q_i((X_n))=\left(\sum_n q_{H,i}(X_n)^{p/i}\right)^{i/p},
 \qquad q_{H,i}(X)=|\exp X|_H^i.
\]
The continuous absolutely homogeneous positive $q_{H,i}$ is equivalent to a Euclidean norm $\|\cdot\|_{W_i}$ by compactness of the finite-dimensional ordinary unit sphere. Thus if $p\ge s$, all $p/i\ge1$ and the displayed layer metrics are uniformly equivalent to the norms of their respective $\ell^{p/i}$ spaces, with equivalence constants depending only on the fixed factor and the layer, not on the number of factors. The convex-hull criterion then holds (a convex combination of the $q_i$ unit-ball vectors has bounded norm and therefore bounded $q_i$). Conversely if $p<s$, take $m$ vectors in the weight-$s$ layer of the product, each supported in its own distinct coordinate and with its sole entry a fixed $q_{H,s}$ unit vector. Each is in $B_{m,s}$; the value of $q_s$ on their average is
\[
 \left(m(1/m)^{p/s}\right)^{s/p}=m^{s/p-1},
\]
which is unbounded. By Theorem~\ref{criterion} this excludes even a topological group isomorphism not required to preserve dilations. We have proved the threshold assertion.

\begin{lemma}\label{lem:comm}
The commutator subgroup $H'=[H,H]$ equals the higher-layer exponential subgroup. There exist $L\in\mathbb N$ and $C>0$ such that every $h\in H'$ can be represented as
$h=\prod_{l=1}^L[a_l,b_l]_{\mathrm{grp}}$ with
$|a_l|_H,|b_l|_H\le C|h|_H$.
\end{lemma}
\begin{proof} The inclusion in that subgroup follows because the first-coordinate quotient is abelian. For the other direction, each higher layer is spanned by length-$i$ Lie brackets of horizontal vectors, by stratification. Iterated group commutators on the corresponding horizontal exponentials generate arbitrary coefficients of those bracket vectors in their first possible layer, with no lower components, by the same leading-weight BCH calculation used for \eqref{bracket}. By taking finite products one can therefore match the weight-two component of any desired higher-layer element, and multiply by inverse products to leave a remainder with only weights at least three. Repeating in ascending order up to weight $s$ gives a finite product of group commutators representing the original element: an iterated group commutator is itself a group commutator at its outermost bracket, and inverses of commutators are commutators with the two arguments interchanged. This proves the equality, and $H'$ is closed by its description in exponential coordinates.

To pass from each coordinate algebraic subgroup to the product algebraic subgroup requires a uniform representation length and size bound. For each positive integer $m$ let
\[
 K_m=\left\{\prod_{l=1}^m[a_l,b_l]_{\mathrm{grp}}:
                                  |a_l|_H,|b_l|_H\le m\right\}
             \subset H'.
\]
Shorter representations can be padded by trivial commutators. Each $K_m$ is compact, since the homogeneous closed radius-$m$ ball is compact in the finite-dimensional group: its gauge is bounded above and below by the maximum of the layer Euclidean coordinate powers $\|X_i\|^{1/i}$ by homogeneity and compactness of the corresponding graded unit sphere. Group multiplication and commutators are continuous. The $K_m$ exhaust $H'$ by the preceding algebraic equality. The Baire category theorem in the locally compact, complete group $H'$ implies that some $K_m$ has nonempty relative interior. If $u\in\operatorname{int}_{H'}K_m$, the set $u^{-1}\operatorname{int}_{H'}K_m$ is a neighborhood of the identity in $H'$. Every element of that neighborhood lies in $K_m^{-1}K_m$, and thus is a product of at most $2m$ commutators with entries of radius at most $m$. Inverses only reverse the ordering and interchange the commutator inputs, preserving this bound.

Since dilations preserve $H'$, choose a fixed positive dilation parameter $t_0$ sufficiently small to send its closed unit ball into that identity neighborhood. This follows because the original radius is homogeneous and an identity neighborhood contains a relative open radius ball. Undo the dilation after applying the uniform $2m$-commutator representation. It follows that every element of the unit ball of $H'$ is a product of at most $L=2m$ commutators with input radii bounded by $C=m/t_0$. For any nonzero $h\in H'$, first dilate by $1/|h|_H$ and afterwards back by $|h|_H$. Therefore one obtains
\begin{equation}\label{boundedcomm}
 h=\prod_{l=1}^L[a_l,b_l]_{\mathrm{grp}},\qquad
 |a_l|_H,|b_l|_H\le C|h|_H
\end{equation}
with constants independent of $h$ (use the trivial representation at the identity).
\end{proof}

\begin{proposition}\label{prop:commproduct}
For every $1\le p<\infty$, the algebraic commutator subgroup satisfies
\begin{equation}\label{commutatorproduct}
 [G_p,G_p]=\{(h_n)\in G_p:h_n\in H'\text{ for all }n\}.
\end{equation}
This is a closed subgroup, homeomorphic as a space to the separable Banach space $\bigoplus_{i=2}^s\ell^p(W_i)$.
\end{proposition}
\begin{proof}
The direct inclusion is preserved by each coordinate projection. In the reverse direction represent every $h_n$ by \eqref{boundedcomm}, with the same length $L$ and the bound proportional to $|h_n|_H$. For every fixed $l$ the two input sequences $(a_{n,l})_n$ and $(b_{n,l})_n$ belong to $G_p$, because their $p$-power sums are bounded by $C^p\sum_n|h_n|_H^p<\infty$. Their group commutators taken coordinatewise and multiplied over $l$ reproduce the original sequence. Hence $(h_n)\in[G_p,G_p]$. As coordinate projections are continuous and $H'$ is closed, \eqref{commutatorproduct} also proves closedness.

For a sequence in \eqref{commutatorproduct}, write $h_n=\exp(\sum_{i=2}^s X_{n,i})$. From the finite-dimensional homogeneous norm comparison,
\[
 |h_n|_H\asymp \max_{2\le i\le s}\|X_{n,i}\|_{W_i}^{1/i}.
\]
Define the radial homeomorphism of each ordinary vector layer
\[
 f_i(X)=
 \begin{cases}
   \|X\|_{W_i}^{1/i-1}X,&X\ne0,\\
   0,&X=0.
 \end{cases}
\]
Its inverse is $Y\mapsto\|Y\|_{W_i}^{i-1}Y$ (with value zero at the origin); both are continuous at zero because their output norms are the respective powers $1/i$ and $i$ of their input norms. Consequently the coordinate map
\[
 (h_n)_n\longmapsto
 \big((f_i(X_{n,i}))_n\big)_{i=2}^s
 \quad\text{from }[G_p,G_p]\text{ to }\bigoplus_{i=2}^s\ell^p(W_i)
\]
is well-defined and bijective: the finite maximum raised to power $p$ is comparable to the sum over the finitely many layers of the $p$-th powers, and the coordinate homeomorphisms are bijections. It is a homeomorphism. Indeed, convergence in either space amounts to convergence of each fixed coordinate and uniformly small radius tails as above; the homogeneous norm comparison shows the radius tails in the group are comparable to the sums of layer $p$-power tails after applying the maps. The one-factor coordinate homeomorphisms preserve convergence of each fixed coordinate. The target is a separable Banach space, for $p\ge1$ and finitely many finite-dimensional layers. The maps give a homeomorphism as asserted.
\end{proof}
This completes Theorem~\ref{product}.

In the example with $s=2$, $p=1$ and $H$ the first Heisenberg group, the algebraic commutator subgroup of the product has scalar additive coordinates in $\ell^{1/2}$. As in \cite[Proposition 5.10]{LLM}, this coordinate topology is not that of a normed additive space. But the signed square root map identifies it homeomorphically as a space with $\ell^1$. By \eqref{commutatorproduct}, this is the algebraic commutator subgroup $[G_1,G_1]$, answering the homeomorphism question in \cite[Question~8.2]{EGLL} in the negative.

\section*{Declaration of AI assistance}
OpenAI's ChatGPT was used extensively in the mathematical exploration, development of proofs, computational checks, literature review, and preparation of this manuscript. The authors directed the research and selected the results presented in this work. The authors take full responsibility for the mathematical claims and the final manuscript.

\end{document}